\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.07in,top=1.02in,bottom=1.05in,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathpazo,microtype,booktabs,xcolor,fancyhdr,tikz,hyperref}
\definecolor{navy}{HTML}{133450}
\definecolor{pine}{HTML}{006A63}
\definecolor{clay}{HTML}{963B20}
\definecolor{graytext}{HTML}{465768}
\hypersetup{colorlinks=true,linkcolor=navy,citecolor=pine,urlcolor=pine,
pdfauthor={Kunal Tyagi},pdftitle={Approximate matching with missing collisions},
pdfsubject={A robust rank bound for sunflower tests over arbitrary alphabets}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\smallhead}[1]{\par\smallskip\noindent{\color{pine}\textbf{#1}}\enspace}
\newcommand{\C}{\mathbb C}
\newcommand{\nm}[1]{\lVert #1\rVert}

\newcommand{\eps}{\varepsilon}

\begin{document}

\newcommand{\bk}{\mathcal A}
\newcommand{\SR}{\mathcal R}
\newcommand{\pr}{\mathbb P}
\thispagestyle{empty}
\begin{center}
{\color{navy}\LARGE\bfseries Approximate matching with missing collisions\par}
\vspace{.5em}
{\large A robust rank bound for sunflower tests over arbitrary alphabets\par}
\vspace{.5em}
{\small Kunal Tyagi\quad\href{mailto:hello.jay.tyagi@gmail.com}{hello.jay.tyagi@gmail.com}\quad 1 January 2027}
\end{center}

\begin{abstract}
Consider scores that equal one on $r$ copies of any record and are small on distinct records forming a sunflower. All other entries are unrestricted. For fixed $r\ge3$ we prove a tradeoff between rank, the number of fields, and the squared error on the specified entries alone. The bound has no dependence on alphabet sizes and persists under limits taken only on observed coordinates. It implies that two encoders in any multilinear model need width $\Omega(\log N)$ at fixed tolerance when the number of fields is small compared with $\log N$. This is sharp. We also bound the probability of large errors under independent sampling and give examples attaining the exponential scale, even after conditioning on a valid negative. The proof builds on the geometric sunflower comparison and the correlation theorem of arithmetic tensor geometry. In the correction branch of a recursive test, we split a label between two sets of senders to control the output norm even when the senders disagree.
\end{abstract}

\section{A matching test with no single substitutions}
Consider three views of a record with two categorical attributes. On the triple
\[
  (\text{red},1),\quad(\text{red},2),\quad(\text{red},3)
\]
we ask for a score near zero. Replace the final number by 2, or the final color by blue, and the score is completely free. In particular every test that changes just one view of a positive example is missing. How much information must each view communicate in order to compute the scores still required?

Let $W$ be any set of $N\ge 2$ distinct words in $\prod_{j=1}^k\Sigma_j$. Each alphabet is finite. Fix $r\ge 3$. A tuple in $W^r$ is \emph{admissible} if in each column the symbols are constant or pairwise distinct. Let $\bk$ be the ordered admissible tuples other than the diagonal. All $r$ words of any tuple in $\bk$ are different, since two equal words would force every column to be constant. A numerical score $T$ has $T(x,\ldots,x)=1$. Only its values on $\bk$ and the diagonal are observed.

This model separates two objectives. A perfect ranking with margin one is easy. Assign distinct integer names $z(x)$ and take
\[
  1-\sum_{i=2}^r \big(z(x_i)-z(x_1)\big)^2 .
\]
This is a multilinear form on width-three embeddings $(1,z,z^2)$, and every negative ranks below its positive. Its values can be very negative. We ask for a numerical approximation to equality, as one might require before using the score as a kernel weight.

\subsection{Main inequality}
Write $\log=\log_2$. A simple array is $\prod_i a_i(x_i)$ with complex functions $a_i$. The CP rank of a full array is the least number of simple arrays in a sum representing it. For $m\ge1$ an integer, let $R_m$ be the least $R$ for which sums of $R$ simple arrays converge to $T^m$ entrywise on the observed coordinates. No convergence on missing coordinates is required. In particular any CP rank bound on an actual completion raised entrywise to the $m$th power bounds $R_m$ from above.

\begin{theorem}[Observed error and rank]\label{t:main}
With $\rho_r=1/(32(r-1)^2+1)$ there are constants $C_r=O(r^3)$ such that
\begin{equation}\label{e:main}
 \rho_r\log N \ \le\ C_r k+\log R_m+
 \log\left(1+\frac1N\sum_{u\in\bk}|T(u)|^{2m}\right).
\end{equation}
The same statement holds for $N$ distinct sets of size at most $k$ if $\bk$ consists of the ordered $r$-tuples of distinct sets whose pairwise intersections are all the same. The constants are uniform over alphabets, ground sets and subfamilies.
\end{theorem}

For example, if the total squared error on observed negatives is at most $N$ and $k=o(\log N)$, the required rank is polynomial in $N$. At fixed entrywise error the conclusion for rank is different. Taking powers will connect the two regimes.

\begin{theorem}[Width and sampling]\label{t:width}
Let $T(x_1,\ldots,x_r)=L(f_1(x_1),\ldots,f_r(x_r))$, where $L$ is any multilinear form and the maps $f_i$ have finite widths $d_i$. Let $d$ be the second largest width. Fix $0<\eps<1$. In either setting of Theorem~\ref{t:main} the following hold.
\begin{enumerate}
\item For $k\le c_r\log N$ with $c_r>0$ sufficiently small and $N$ large, uniform error at most $\eps$ on $\bk$ requires $d=\Omega_{r,\eps}(\log N)$. Maximum width $O_\eps(\log N)$ suffices. At error $N^{-a}$ with $a>0$ fixed, $d\ge N^{\Omega_{r,a}(1)}$.
For varying tolerance put $u=\log(1/\eps)$ and $m=\lceil(r-1)\log N/(2u)\rceil$. In the same range of $k$ the explicit bound is
\begin{equation}\label{e:variable}
 d\ge m\left( e^{-1}2^{(\rho_r\log N/2-1)/((r-1)m)}-1\right).
\end{equation}
In particular, as $u\to\infty$ with $u\le\sqrt{\log N}$,
\[
 d=\Omega_r\left(\frac{\log N}{u}\,\eps^{-\rho_r/(r-1)^2}\right).
\]
For real scores the degree in the rank argument can also be reduced near $\eps=1$ by Chebyshev amplification, as detailed in Section~\ref{s:tests}.
\item For any law $\mu$ on the records, draw $X_1,\ldots,X_r$ independently from $\mu$. Let $B$ denote the event $X\in\bk$ and $|T(X)|>\eps$. There is a constant $A=A(r,\eps)$ such that
\begin{equation}\label{e:prob}
 \pr(B)+\sum_x\mu(x)^r \ \ge\ 2^{-A(k+d)}.
\end{equation}
If the diagonal probability is at most half this lower bound, the remaining half lower bounds both $\pr(B)$ and $\pr(B\mid X\in\bk)$.
\end{enumerate}
\end{theorem}

Both terms $k,d$ in the exponent are necessary in the worst case. Section~\ref{s:tests} exhibits a family attaining an upper bound $\exp(-\Omega_{r,\eps}(k+d))$ for the conditional error with arbitrarily small diagonal probability. Section~\ref{s:scope} discusses the distinction from learning with a general nonlinear head.

\smallhead{How few tests suffice?}
For $N=2^{l^4}$ and $k=2l^2$, Section~\ref{s:scope} constructs families where a uniform tuple is a tested negative with probability at most $\exp(-\Omega_r(l^2))$. Every subfamily on which all distinct tuples are tested has size at most $2^{l^3}=N^{o(1)}$. Yet the width bound at fixed tolerance grows as $\log N$ on the full family.

\subsection{Relation to prior results}
The sunflower comparison of \cite[Corollary 12.3]{S} already lets an exact, low-rank array remove all exceptional tuples. We use the planar construction in Part~I and make no claim to its stronger dependence on $r$ in the exact case in Part~II. A numerical error presents an additional problem. The exact tests can have uncontrolled outputs on a column of pairwise distinct letters. Even a tiny residual score can then dominate the output norm. The correlation theorem of \cite[Theorem 8.3]{G} provides the necessary comparison \emph{after} this difficulty has been resolved.

The rank amplification by powers follows the perturbed identity method of Alon \cite{Alon}. A direct matrix argument would have to fill missing entries. For example, unfold one view against a repeated tuple in the other $r-1$ views. Every off-diagonal entry of the resulting square matrix is missing. A head can also ignore any one view, so a lower bound on each individual unfolding would be false. Multilinear similarities occur in multimodal learning \cite{Symile}. We allow a dense core, arbitrary encoders, and no norm or precision restrictions. Our observation rule and error criterion are specific assumptions, independent of an algorithm for fitting such a model.

\subsection{Technical overview}
The comparison has two budgets. The first measures how much shared information is needed to carry out a test. The second measures how much a surviving error can contribute to the squared norm. A test can be cheap in the first budget and expensive in the second.

\smallhead{Why the norm matters.}
Keep the ordered input words in orthogonal registers throughout the computation. On a constant column the test should return a fixed tensor $Q_j$. On a column with a partial collision it must return zero, since the score there is unrestricted. On a column with all letters different we can tolerate a nonzero return, provided its norm is at most that of $Q_j$. Multiplying the column tests then gives a diagonal contribution of squared norm $N\prod_j\|Q_j\|_F^2$. The remaining contribution is bounded by the observed squared error times $\prod_j\|Q_j\|_F^2$. Without the column norm bound, even a single expanding test repeated across fields could multiply the error by a factor exponential in $k$.

\smallhead{Where the loss arises.}
The exact comparison in \cite[Part I]{S} uses a promise about the sources of a broadcast. When they agree, the receiver obtains the prescribed label. When they disagree, a character sum can leave many orthogonal basis vectors. For $h$ sites and $b$ bits, the count can be bounded by $2^{(h-1)b}$, whereas the prescribed return has squared norm $2^b$. This gives a norm ratio bound of $2^{(h-2)b/2}$. A column with distinct letters can activate precisely this unpromised branch.

The matching recursion shortens a label by one bit. Two unequal labels then have a single false match among the $2^b-1$ possible matchings. Removing it requires a subtraction. Relative to the shared matching register, this subtraction gains a factor $1/\sqrt{2^b-1}$. For five sites the full broadcast bound grows too quickly for that gain to control the accumulated corrections.

\smallhead{Splitting the broadcast.}
In the subtraction there are two groups of sources, each internally consistent. Send a prefix from one group alone. This preserves the promise even when the two groups disagree. Use both groups for the suffix. With prefix length $\lfloor\alpha b\rfloor$, the possible norm growth now depends only on the remaining bits. The normalized corrections are summable when $(h-2)(1-\alpha)<1$.

Why retain a suffix at all? The cost of a shared label is its bit length times the semiperimeter of the convex hull of the participating sites. Changing the source changes this hull. In the notation of Lemma~\ref{l:split}, the original construction has a saving of $g$ per bit, and the prefix spends $c_*$ of that saving per bit sent. The slack $g-\alpha c_*$ must remain positive so that the cost of the correction, including the sublinear broadcast overhead, fits within the matching register budget at large $b$. The site placement allows both inequalities to hold. For a whole column we repeat a separate three-site test that reduces the norm ratio by $1/\sqrt{2}$ on distinct letters. A bounded number of copies for fixed $r$ brings the ratio down to one.

\smallhead{From tests to rank.}
We use the matching and broadcast constructions of \cite{S} and the planar systems of \cite{G}. The next section states the required rules for restrictions, products, direct sums and shared labels, together with the Frobenius cosine inequality. The rank decomposition costs a shared selector of size $R$. The independent word registers cost $2\log N$ in the chosen geometry, while the diagonal target carries one common word worth $D\log N$ with $D>2$. The cosine inequality charges the observed error against this difference. Dividing by $D$ gives the coefficient $\rho_r$ in Theorem~\ref{t:main}.

\section{What the geometric comparison measures}
The external geometric input is \cite[Theorems 1.1, 5.8 and 8.3]{G}. We state precisely the part needed. We give the controlled constructions over $\C$, adapting \cite[Part I]{S}. The characteristic assumption used for a degree argument in Part~II of that paper plays no role.

Let $S$ be a finite set of distinct sites in the plane. Write $\Delta(I)$ for the semiperimeter of the convex hull of $I\subseteq S$, with the length for a segment and zero for a point. Put
\[
 E_I(j)=\bigotimes_{v\in I} e_j,\qquad G_I(n)=\sum_{j=1}^n E_I(j).
\]
The basis at every site is orthonormal. A product of shared labels is a tensor product of such $G_I(n)$, grouping all registers at the same site into one local space. A restriction applies a linear map at each site. In particular a site can retain a basis control $x$ and act by $e_x\otimes v\mapsto e_x\otimes M_xv$. All tensor operations below use this convention.

An ordinary planar system $H$ assigns logarithmic values to tensors. The properties used here are
\begin{enumerate}
\item $H$ cannot increase under restriction, adds under products, is unchanged by adjoining trivial factors, and $H(G_I(n))=\Delta(I)\log n$.
\item For tensors on $K$ with $\tau=\Delta(K)>0$, a direct sum with separate blocks at every site of $K$ satisfies
\[
 2^{H(X\oplus_K Z)/\tau}=2^{H(X)/\tau}+2^{H(Z)/\tau}.
\]
We evaluate it on $K$ before adjoining trivial factors outside $K$.
\item Let $Y$ be a product of shared labels on $S$. For any $X$ in the same format define the absolute Frobenius cosine by $\gamma=|\langle X,Y\rangle|/(\nm X_F\nm Y_F)$. If this is positive, then
\begin{equation}\label{e:angle}
 H(Y)\le\sup_{H'}H'(X)+\Delta(S)\log(\gamma^{-2}).
\end{equation}
\end{enumerate}
The last assertion uses existence of a modular spectral plane and takes the supremum over ordinary systems on the entire plane. The value of $Y$ is common to all of them. A singleton or one-letter factor is harmless. Contract the corresponding registers against the normalized target vectors, which can only increase the cosine and decrease the value of $X$ \cite[after Corollary 8.4]{G}. The construction below works simultaneously for all the systems in this supremum.

Call $H(R)-H(Q)$ the net cost of a resource $R$ with prescribed return $Q$. Norms of actual outputs will be measured relative to $\nm Q_F$. These two quantities require separate estimates.

\subsection{A broadcast with a norm bound}
\begin{lemma}\label{l:broad}
For disjoint nonempty sets $I,J$ with $h=|I\cup J|\le5$ and $b\ge1$, a resource and local maps controlled at $I$ can produce
$G_I(2^b)\otimes E_J(x)$ when the sources all hold the same $b$-bit label $x$. Its cost relative to $G_I(2^b)$ is at most
\[
 (\Delta(I\cup J)-\Delta(I))b+O(\Delta(I\cup J)\sqrt b).
\]
For arbitrary fixed source labels the output norm divided by $\nm{G_I(2^b)}_F$ is at most $2^{(h-2)b/2}$. Zero-bit transmissions can be omitted.
\end{lemma}

\begin{proof}
The cost estimate is the construction in \cite[Lemma 4.1]{S}. We include details to justify uniformity and to control inconsistent inputs. Write $u=|I|$, $v=|J|$, $n=2^b$. If $u=1$ or $b\le3$, select the input label of one source in $G_{I\cup J}(n)$, erase the unused source legs by sending each basis vector to one, and carry an independent $G_I(n)$ through. Its cost as an extra input cancels that of the prescribed return. The bound follows since either $\Delta(I)=0$ or $b\le3$. The output norm is $\sqrt n$.

Let $u\ge2$ and $b>3$. Choose $d=\lceil\sqrt b\rceil+4$, $q=2^d$, $l=\lceil b/d\rceil+6$. In the grid $\{0,\ldots,q-1\}^l$ choose $n$ vectors of one squared norm to label the alphabet $D_0$. For each $x\in D_0$ choose an ordered list $V_x$ of $n$ distinct vectors of common norm and common inner product with $x$. These choices exist by pigeonholing. Each statistic has at most $1+l(q-1)^2\le q^3$ values and $q^{l-6}\ge n$.

On uniform input $x$, a site $j$ of $I$ emits the basis index of $w_j\in V_x$, and each site $\ell$ of $J$ emits $g_\ell\in D_0$. Give a configuration coefficient one precisely when
\begin{equation}\label{e:sphere}
 \sum_{\ell=1}^v g_\ell=v x+\sum_{j=2}^u w_j-(u-1)w_1 .
\end{equation}
Taking inner products with $x$ forces each $g_\ell=x$ by equal norms. Then $w_1$ is an average of vectors of its own norm, so all $w_j$ agree. Exactly the promised terms remain.

To implement the coefficient, let $L=(u+v-1)(q-1)+1$ and $\Gamma=(\mathbb Z/L\mathbb Z)^l$. Coordinate differences in \eqref{e:sphere} have magnitude below $L$. Sum the characters of $\Gamma$ evaluated at the difference and divide by $|\Gamma|$. This is a local operation on $G_{I\cup J}(|\Gamma|)$, since the character of the difference is a product of local phases, with the $vx$ term and the division assigned to source one. Each source uses its own list. Finally $\log|\Gamma|=l\log L\le b+O(\sqrt b)$. Subtract the cost of $G_I(n)$.

Even if the lists differ, character orthogonality gives coefficients zero or one. Fix every output except one target. Its vector is determined in $\Gamma$ because it has coefficient one in the equation. Distinct vectors of $D_0$ remain distinct modulo $L\ge q$. Thus the squared norm is at most $n^{h-1}$. The squared norm of the prescribed return is $n$, proving the ratio bound.
\end{proof}
\section{A comparison stable on inconsistent inputs}
Let $U,V,Z$ be disjoint nonempty groups of sites carrying labels $x_U,x_V,y$. Within each group its own label is always uniform. Set $P=U\cup V$, $K=P\cup Z$, $h=|K|\le5$, $\tau=\Delta(K)>0$. Define
\[
 g=\Delta(P)+\Delta(Z)-\tau,\qquad
 c_*=\Delta(U\cup Z)-\Delta(U)-\tau+\Delta(P).
\]
A comparison for $(U,V)\to Z$ must return a fixed tensor if all labels agree, and zero if $x_U=x_V\ne y$.

\begin{lemma}[Different sources for different bits]\label{l:split}
Suppose $c_*\ge0$ and $0<\alpha<1$ satisfy
\[
 (h-2)(1-\alpha)<1,\qquad \delta=g-\alpha c_*>0 .
\]
For every bit length there is a comparison with a product of shared labels as return and net cost $O(\tau^2/\delta)$. The norm ratio on all assignments is at most a finite $F$ depending only on the slack in the first inequality.
\end{lemma}

\begin{proof}
Use the matchings of \cite[Section 5]{S}. At $b$ bits, put $n=2^b$. Every nonzero $b$-bit string $p$ pairs $x$ with $x\oplus p$, where $\oplus$ denotes binary XOR. Name these pairs bijectively by $(b-1)$-bit strings, using $\pi_p(x)$ for the name of the pair containing $x$. For $x\ne y$ there is exactly one matching with $\pi_p(x)=\pi_p(y)$, namely $p=x\oplus y$. A shorter comparison on the names therefore introduces one false match that must be subtracted.

\smallhead{Constructing the subtraction.}
Write $a=\lfloor\alpha b\rfloor$ and $s=b-a$. Supply three independent resources of Lemma~\ref{l:broad}. Write $L_b$ for their product and $V_b$ for the product of their prescribed source returns. We seek an additional output label in the nonzero strings at every site of $K$.
\begin{enumerate}
\item Send $y$ from $Z$ to $P$. This is always a promised transmission. At each $j\in P$ compute and retain $p_j=x_j\oplus y$, using the label $x_j$ at that site. Kill the term if any $p_j$ is zero, by local projection.
\item Send the first $a$ bits of $p_j$ from $U$ alone to $Z$. This transmission is always promised too. The sites of $V$ keep their own matching labels.
\item Send the remaining $s$ bits from all of $P$ to $Z$. Join the received parts at each site of $Z$. Project away a zero \emph{full} string there.
\end{enumerate}
When $x_U=x_V=x$, this gives zero if $x=y$, and $V_b\otimes E_K(x\oplus y)$ otherwise. When the labels differ, the first two transmissions still give fixed returns and deterministic basis labels, unless the term has vanished. Only the suffix can leave the promise. Combining the parts is a relabeling of basis vectors and projection cannot increase the norm. Thus the subtraction output $C_b$ obeys
\begin{equation}\label{e:norm}
 \nm{C_b}_F/\nm{V_b}_F\le 2^{(h-2)s/2}.
\end{equation}
This bound concerns fixed controls, with no inference about an operator norm on superpositions.

The three cost bounds sum to
\begin{align}
 H(L_b)-H(V_b)&\le(\tau-\Delta(Z))b+
  (\Delta(U\cup Z)-\Delta(U))a \nonumber\\
 &\hspace{1em}+(\tau-\Delta(P))s+O(\tau\sqrt b)\nonumber\\
 &=(\tau-g)b+c_*a+O(\tau\sqrt b)\le(\tau-\delta)b+O(\tau\sqrt b).
 \label{e:cost}
\end{align}
The change of source occurs only in the subtraction. Charging its linear cost at each step of the main recursion would lose the result.

\smallhead{Recursion.}
Start with $\SR_0=Q_0=1$. Define the prescribed return and the input by
\begin{align*}
 Q_b&=Q_{b-1}\otimes V_b\otimes G_K(n-1),\\
 \SR_b&=\big(\SR_{b-1}\otimes V_b\otimes G_K(n-1)\big)
             \oplus_K\big(Q_{b-1}\otimes L_b\big).
\end{align*}
The first branch uses the common matching $p$ to run the shorter comparison on the three pair names. It keeps $p$ and $V_b$. The second keeps $Q_{b-1}$ and performs the subtraction just described, multiplying by $-1$ at one site. Both maps land in the same output registers. The shorter comparison has internally uniform controls in each of the three groups for each matching. If all symbols agree, every matching survives and the second branch vanishes. If $x_U=x_V\ne y$, just the false match survives and cancels exactly. This proves the required identities by induction.

Let $f_b$ be the maximum norm ratio over assignments. Different matchings in the first branch are orthogonal in the retained label. Using the triangle inequality between the branches and \eqref{e:norm} gives
\[
 f_0=1,\qquad f_b\le f_{b-1}
  +\frac{2^{(h-2)s/2}}{\sqrt{2^b-1}}.
\]
The increments are summable since $s\le(1-\alpha)b+1$. For cost, put $w_b=2^{(H(\SR_b)-H(Q_b))/\tau}$. The direct sum on $K$ gives
\[
 w_b=w_{b-1}+\frac{2^{(H(L_b)-H(V_b))/\tau}}{2^b-1}
 \le w_{b-1}+2^{1-\delta b/\tau+C\sqrt b}
\]
for an absolute $C$. With $\beta=\delta/\tau\in(0,1]$, use $C\sqrt b\le\beta b/2+C^2/(2\beta)$ and sum the geometric series. This gives $\log w_b=O(1/\beta)$, proving the claim.
\end{proof}

\section{One column at constant cost}
Use the original planar placement of \cite[Section 3.2]{S}. Set
\[
 t=\frac1{2(r-1)},\quad \eta=\frac{t^2}4,\quad
 D=2+\eta,\quad y_i=1-\frac{i}{r-1}\quad(1\le i\le r-2).
\]
The anchor groups $A,B$ lie on the unit vertical segments at horizontal positions $0,1+\eta$. Each contains the endpoints and a site at each $y_i$. Satellite $Z_i$ is the point $(t,y_i)$. The full placement has semiperimeter $D$, while individual group semiperimeters sum to two. One label per group controls all its sites.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,font=\small]
\foreach \a/\txt in {0/{I.\quad Anchor and satellite},5.9/{II.\quad Two satellites}}{
 \begin{scope}[xshift=\a cm]
 \draw[graytext!40] (0,0) rectangle (4,2.58);
 \draw[navy,very thick] (0,0)--(0,2.58) (4,0)--(4,2.58);
 \foreach \yy in {0,0.65,1.93,2.58}{
  \fill[navy] (0,\yy) circle(1.6pt) (4,\yy) circle(1.6pt);}
 \node[above] at(0,2.63){$A$}; \node[above]at(4,2.63){$B$};
 \node[below] at (2,-.12){\txt};
 \end{scope}}
\filldraw[fill=pine!14,draw=pine,thick] (0,0)--(1,1.93)--(0,2.58)--cycle;
\filldraw[fill=pine!14,draw=pine,thick] (5.9,.65) rectangle (6.9,1.93);
\draw[clay,dashed,thick] (6.9,1.93)--(5.9,.65);
\foreach \xx in {1,6.9}{
 \foreach \yy/\ss in {.65/j,1.93/i}{
  \fill[pine] (\xx,\yy) circle(2pt);
  \node[right,pine] at (\xx,\yy){$Z_{\ss}$};}}
\draw[->,clay,thick] (.11,2.58)--node[above]{\footnotesize prefix} (3.9,2.58);
\draw[<->,navy] (7.95,.65)--node[right]{$l$}(7.95,1.93);
\end{tikzpicture}
\caption{Sites used to test an implication, schematic. On the left the two endpoints of $A$ can send the prefix without $Z_i$. On the right the dashed diagonal closes the triangle for the prefix transmission from $Z_i$ to two sites of $A$.}
\label{fig:placement}
\end{figure}
\smallhead{An anchor and a satellite imply the other anchor.}
Use endpoints of the first anchor for $U$, $V=Z_i$ and endpoints of the second for $Z$. Here $h=5$, $\tau=D$, and $c_*=\Delta(P)-1$ since the anchor endpoints span the rectangle. Adding a satellite at horizontal distance $u\ge t$ and height $y$ increases the semiperimeter by
\[
 c_*=\tfrac12\left(\sqrt{u^2+y^2}+\sqrt{u^2+(1-y)^2}-1\right)
 \ \ge\ \frac{2t^2}{1+\sqrt{1+4t^2}}>0.94\,t^2 .
\]
The inequality is the triangle inequality and $t\le1/4$. For $\alpha=7/10$ we have $3(1-\alpha)=0.9$ and $\delta=0.3c_*-\eta>0.032\, t^2$. Each such test costs $O(r^2)$.

\smallhead{Two satellites imply $A$.}
For $i<j$ take $U=Z_i,V=Z_j$, and $Z$ the two sites of $A$ at their heights. Write $l=|y_i-y_j|\ge2t$. Here $h=4$, $\tau=l+t$, $g=l-t$, and the triangle in Figure~\ref{fig:placement} gives
\[
 c_*=\tfrac12(l-t+\sqrt{l^2+t^2}),\qquad
 g/c_*\ge\frac2{1+\sqrt5}>\frac9{16}.
\]
Thus $\alpha=9/16$ gives $2(1-\alpha)<1$, $\delta=\Omega(l)$ and cost $O(l)$. For $r=3$ there are no satellite pairs.

\smallhead{The anchors imply each satellite.}
Take the two anchor sites at $y_i$ and the intervening $Z_i$. We give the one-target construction of \cite[Lemma 3.2]{S} with its norm calculation. For alphabet size $q$, supply a shared label indexed by $z\in\{0,1\}^q$ at the three sites. Each source deletes from $z$ the bit indexed by its own symbol, retaining the other bits in order. The first multiplies by $(-1)^{z_x}/2$ for its symbol $x$. The target sends its basis vector to $(-1)^{z_y}$ for its symbol $y$. When the sources agree, summing over the deleted bit gives zero if $x\ne y$, and otherwise a shared label of size $2^{q-1}$ on the two sources. The net cost is $1+\eta$, since the target lies between them. When the deleted coordinates differ, the pair of retained strings determines $z$. The squared norm of the output is $2^q/4$ versus $2^{q-1}$ for the prescribed return.

\smallhead{Combining the tests.}
If the anchors agree, all satellites must agree with them. If an anchor agrees with a satellite, the other anchor must also agree. If two satellites agree they force agreement with $A$. Thus every partial repetition violates some implication. Encode a $q$-letter alphabet injectively with $\lceil\log q\rceil$ bits, omitting single-letter columns. Use the tensor product of the comparisons for a column. The cost is $O(r^3)$, since there are $2(r-2)$ tests of the first type and $O(r^2)$ others. The norm ratio is at most $F^{e_r}$, where $e_r=2(r-2)+\binom{r-2}2$ and $F\ge1$ is an absolute bound for the two splits. We can even make this ratio at most one. Add $\lceil 2e_r\log F\rceil$ identical copies of the last comparison for $Z_1$. Each reduces the norm ratio on every all-distinct column by $1/\sqrt2$. The added cost is $O(r^2)$. A constant column gives the prescribed return in every factor. For any site shared across tests take one tensor product of its operations under the same retained word control.

\section{From columns to observed error}
\begin{proof}[Proof of Theorem~\ref{t:main}]
First let a full array $M$ with diagonal one have a decomposition into $R$ simple arrays. Give each of the $r$ groups an independent shared word from $W$. Retain the word at every site. A full shared selector $G_S(R)$ weights each ordered word tuple $u$ by $M(u)$, as in \cite[Corollary 12.3]{S}. For each selector value one representative per group multiplies by its corresponding scalar function of its word, and the selector slots are erased. Thus all scalars for the same tuple sum before any norm estimate.

Run the column constructions. Let $Q$ be the product of the prescribed returns and $X$ the resulting tensor. For every $H$,
\begin{equation}\label{e:total}
 H(X)\le 2\log N + D\log R+H(Q)+O(r^3 k).
\end{equation}
The diagonal contribution is $Y=G_S(N)\otimes Q$. Distinct ordered tuples have orthogonal word registers. All inadmissible tuples vanish. By the normalized column bounds,
\[
 \langle X,Y\rangle=\nm Y_F^2=N\nm Q_F^2,\qquad
 \gamma^{-2}=\frac{\nm X_F^2}{\nm Y_F^2}
 \le 1+N^{-1}\sum_{u\in\bk}|M(u)|^2 .
\]
Now $H(Y)=D\log N+H(Q)$, with $H(Q)$ independent of the system. Apply \eqref{e:angle} and take the supremum in \eqref{e:total}. Cancel $H(Q)$ and divide by $D$. This proves the word inequality for $M$, with
\[
 \rho_r=\eta/D=1/(32(r-1)^2+1),\qquad C_r=O(r^3).
\]
For the claimed $R_m$, take full arrays approaching $T^m$ on the observed coordinates. Eventually their diagonal entries are nonzero. Divide each first-view slice by its own diagonal entry. This preserves the rank upper bound and the observed limits. The inequality passes to the limit since its sum has only finitely many specified entries.

For sets, first pad each short set to size $k$ with elements private to that set. This preserves all pairwise intersections of distinct sets. Independently color each ground element uniformly with one of $k$ colors. As in \cite[Section 2.1]{S}, some coloring leaves $N'\ge (k!/k^k)N\ge e^{-k}N$ sets with all colors. Reading these in color order gives words. An admissible negative of these words is a sunflower of distinct sets. Restriction cannot increase $R_m$. Replace $N'$ on the left by $N$ at an additive cost of $\rho_r k\log e$, and in the error denominator at cost at most $k\log e$. If $N'=1$ the word bound used here is trivial. This proves the assertion with $C_r=O(r^3)$ in both cases.
\end{proof}
\section{Widths and error frequencies}\label{s:tests}
\begin{proof}[Proof of Theorem~\ref{t:width}]
Write $s=\log N$. Expand $L^m$ into degree-$m$ monomials at all views except $\ell$, grouping terms with the same monomial at each of those views. The coefficient of a group is one function of the remaining input. Omitting a widest view yields
\begin{equation}\label{e:power}
 R_m\le\min_\ell\prod_{i\ne\ell}\binom{m+d_i-1}{d_i-1}
 \le\binom{m+d-1}{d-1}^{r-1}.
\end{equation}
For a sum of $d$ simple arrays the last exponent can be replaced by one, by expanding directly in these arrays. If the tested errors are bounded by $\eps$, set
\[
 m=\left\lceil\frac{(r-1)s}{2\log(1/\eps)}\right\rceil .
\]
The last term of \eqref{e:main} is at most one. Take $c_r$ so $C_r c_r\le\rho_r/2$. Then $\log R_m\ge\rho_r s/2-1$. At fixed tolerance $m=O(s)$, whereas
$\log\binom{m+d-1}{d-1}\le d\log(e(1+m/d))=o(s)$ if $d=o(s)$. This proves the first lower bound. For $\eps=N^{-a}$ we have $m=\lceil(r-1)/(2a)\rceil$ and the binomial is at most $(m+d)^m$, giving the polynomial bound.

For varying tolerance use $\binom{m+d-1}{m}\le(e(1+d/m))^m$ in \eqref{e:power} and solve for $d$ to obtain \eqref{e:variable}. To control rounding, put $v=(r-1)s/(2u)$. Since $v\le m\le v+1$ and $u\le\sqrt s$, the exponent in \eqref{e:variable} is at least
\[
 \frac{\rho_r u}{(r-1)^2}-O_r(1+u^2/s).
\]
The loss is bounded in this range, and the exponential eventually dominates the subtracted one. This proves the stated asymptotic bound.

For the upper bound assign independent uniform sign vectors of length $d$ to records, using the same table at the first two views. Use their dot product divided by $d$, with the remaining views scalar constants. Every negative in $\bk$ has different first and second identities. The probability over the table that its magnitude exceeds $\eps$ is at most $2\exp(-d\eps^2/2)$ by Hoeffding's inequality. There are at most $N^2$ pairs. A union bound proves existence.

\smallhead{From every subfamily to independent draws.}
The first part implies the existence of an integer $M=\lceil2^{C(k+d)}\rceil$ for sufficiently large $C=C(r,\eps)$ such that every subset of $M$ records contains a bad ordered tuple. Indeed, on such a subset $k/\log M$ and $d/\log M$ can both be made smaller than the required constants. The restriction uses the same fields and dimensions.

Sample $n=2(r-1)M$ independent records, allowing repetitions. Mark an ordered $r$-tuple of distinct sample positions if their records in that order are bad or all identical. Counting all orderings handles nonsymmetric heads. Delete one position from every surviving mark until none remain. Each record now occurs at most $r-1$ times. Fewer than $M$ distinct records remain, or an ordered violation among them would survive. Therefore at least $n/2$ marks existed initially. Taking expectations gives
\[
 n^r\left(\pr(B)+\sum_x\mu(x)^r\right)\ge n/2.
\]
Absorb fixed factors into $A$ in \eqref{e:prob}. Conditioning on $\bk$ can only increase $\pr(B)$ when it is positive.
\end{proof}

\begin{proposition}[Why conditioning still costs fields]\label{p:upper}
For each $k\ge2$, $d\ge r$, there are arbitrarily large word families with a uniform law and a width-at-most-$d$ multilinear model of diagonal one for which
\[
 \pr(B\mid X\in\bk)\le
 \frac{2r}{r!}(r-1)^{-(r-1)(k-2)}
 \exp\big(-\lfloor d/r\rfloor\eps^2/2\big).
\]
\end{proposition}
\begin{proof}
Choose a cluster $c\in[r]$, $k-2$ symbols $u_j\in[r-1]$, and an index $i\in[q]$, independently and uniformly. The record is
\[
 (c,(c,u_1),\ldots,(c,u_{k-2}),(c,i)).
\]
All-distinct clusters guarantee an admissible negative, with probability $r!/r^r$. A partial repetition of clusters is excluded. When all clusters agree, admissibility forces each $u_j$ to be constant because there are fewer than $r$ symbols. Thus the probability of this second kind of negative is at most $r^{1-r}(r-1)^{-(r-1)(k-2)}$.

Use one disjoint block of $\lfloor d/r\rfloor$ sign coordinates per cluster, activate only the record's own block, and take the normalized first-pair dot product as before. It vanishes across clusters. Average the fixed-pair tail bound over the same-cluster negatives and divide by the displayed lower bound on admissibility. Some fixed table attains the result. Finally $q$ can be taken arbitrarily large. The words are also sets by representing the symbol in each field by its field-symbol pair.
\end{proof}
\subsection{Real scores near unit tolerance}
For a real score let $a=\operatorname{arccosh}(1/\eps)$ and $n=\lceil((r-1)\ln N/2+\ln 2)/a\rceil$. Write $C_n$ for the Chebyshev polynomial of the first kind. The array
\[
 M=\frac{C_n(T/\eps)}{C_n(1/\eps)}
\]
has diagonal one and observed negative entries of magnitude at most $2e^{-na}$, since $|C_n|\le1$ on $[-1,1]$ and $C_n(1/\eps)=\cosh(na)$. Thus its squared error sum is at most $N$. Apply Theorem~\ref{t:main} to $M$ with power one. For each degree $j$ from zero to $n$ the monomial count in \eqref{e:power} bounds the rank contribution, including the constant term. Consequently for $k\le c_r s$,
\[
 \rho_r s/2-1\le \log(n+1)+(r-1)\log\binom{n+d-1}{d-1}.
\]
For $\eps=1-\eta$ with $\eta\downarrow0$, $a\sim\sqrt{2\eta}$, so the degree is $O_r(s/\sqrt\eta)$ compared with $O_r(s/\eta)$ for powers. The displayed inequality retains the degree overhead even for arbitrarily small gaps.

\section{Scope and stress tests}\label{s:scope}
\smallhead{A very sparse family.}
For an integer $l$ tending to infinity let $N=2^{l^4}$, $q=2^{l^3}$ and $k=2l^2$. There exist families of this size with the following simultaneous properties.
\begin{enumerate}
\item The probability of an admissible negative under uniform independent draws is at most $\exp(-\Omega_r(l^2))$.
\item Any subfamily in which every distinct $r$-tuple is admissible has size at most $q=N^{o(1)}$.
\item In every subfamily $W'$ of size at least $2^{2l^3}$, the sum of the logarithms of its observed alphabet sizes exceeds $l^5/2$.
\end{enumerate}
To see this, take $N$ independent words with the first $l^2$ fields uniform on $[r-1]$ and the last $l^2$ uniform on $[q]$, all choices independent. A collision of words has probability at most $N^2/q^{l^2}=o(1)$ by a union bound. A distinct sample of indices can be admissible only if all small fields agree, with probability $(r-1)^{-(r-1)l^2}$. Count only distinct indices, and apply Markov's inequality with a factor two. This proves the first property with probability at least one half. For the second, a nonconstant column with a repeated symbol would supply three rows violating the property, extendible to $r$ distinct rows. Hence a nonconstant field is injective whenever the subfamily has size at least $r$.

For the third, a product of subsets of the large alphabets with at most $2^{l^5/2}$ elements captures any one sampled word with probability at most $2^{-l^5/2}$. Write $M=2^{2l^3}$. The probability any such box captures $M$ words is at most
\[
  2^{l^2q}N^M2^{-Ml^5/2}=o(1).
\]
Take the box of the field supports of $W'$. This proves all three statements simultaneously. Thus neither a large fully tested subproblem nor a small total field budget on a polynomial-size subfamily is required by Theorem~\ref{t:width}.

\smallhead{Imperfect positive coverage.}
If the positive score has magnitude at least $\lambda>0$ on a subpopulation of mass $p$, condition the record law on that subpopulation and divide each first-view embedding by its own diagonal score. A normalized violation implies an original magnitude above $\lambda\eps$. Multiplication of \eqref{e:prob} by $p^r$ then gives the corresponding bound for draws entirely in that subpopulation, including its diagonal contribution.

\smallhead{Limits of the comparison.}
With all alphabets of size $r-1$ there are no observed negatives, even on $(r-1)^k$ records. Some size restriction is indispensable. Conversely, the model can always store a separate table for each identity, and the sign construction presupposes agreement on that table. The theorem bounds the width of the communicated vectors. It gives no lower bound on training data or the cost of learning the table. A hard threshold, an arbitrary nonlinear reader, and merely small mean loss pose different problems. The constants in the geometric argument are poor for sizing present networks. A sharper dependence on tolerance and on the number of views, and extensions beyond multilinear readout with a specified regularity budget, remain open.

\end{document}